\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdftitle={The Eleventh Return and Central Localization of Langton's Ant on Hyperbolic Square Tilings},pdfauthor={T. daesaka}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\W}{\mathcal W_q}
\newcommand{\eps}{\varepsilon}
\newcommand{\Hh}{H_0}
\newcommand{\word}[1]{\mathtt{#1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\len}[1]{\lvert #1\rvert}
\newcommand{\rad}{\ell_H}
\newcommand{\D}{\mathcal D}
\title{The Eleventh Return and Central Localization of Langton's Ant on Hyperbolic Square Tilings}
\author{T. daesaka}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We establish the eleventh positive return of the two-colour Langton ant on the all-white regular hyperbolic square tiling $\{4,q\}$ for every integer $q\ge7$. Its time and the number of distinct squares read before that return are explicit degree-eleven polynomials. A fixed-depth motion-word grammar, an affine predecessor witness and exhaustive separation in a right-angled Coxeter group give a computer-assisted proof, extending an earlier ten-return certificate. We then derive exact concatenation and rotation-orbit interfaces that apply at arbitrary finite syntax depth. All thirteen repeated bodies in the certified prefix have orbit phase width at most two. In the five higher bodies $W_6,\ldots,W_{10}$, all multiple-phase orbit keys lie within reflection distance two of the rotation centre and have adjacent phases. We classify their complete central profiles, the five multiple-phase keys, and all fifteen immediate-placement incidences of those keys, excluding 1,015 distinct alternative incidence conditions uniformly in $q$. A two-body separation interface has an exact recursive pullback and a sufficient fixed-support projection test. A formal-word counterexample shows why localization by itself cannot be propagated through unrestricted concatenation. These results concern the specified prefix and its hierarchy, not infinite recurrence or localization at all future levels.
\end{abstract}

\section{Introduction}
Langton's ant reads and flips one bit at a time, while taking its next direction from that bit. On a regular hyperbolic square tiling, the local valence controls the order of the rotations corresponding to constant-colour runs. Long early trajectories can consequently admit compact nested motion-word descriptions. Symbolic projection of ant trajectories onto colour sequences is developed in Gajardo's work on biregular graphs \cite{gajardo}; computational complexity of the planar model is studied in \cite{complexity}. The present paper concerns exact finite initial dynamics on an infinite family of hyperbolic tilings. We build on the published motion-word framework and ten-return certificate \cite{motion,p10}; we do not claim these earlier return times as new results.

The preceding Hexagon preprint \cite{p10}, whose computational certificate is reconstructed as described in the reproducibility materials, establishes the first ten positive returns for all $q\ge6$. Here we extend that certificate to the eleventh return. We also address a different question: which geometric information at a child's rotation centre suffices to combine repetitions and transport visits into the parent's coordinates? Our results separate three obligations: (i) certifying that a finite proposed word is the true colour trajectory; (ii) describing collision and predecessor interfaces geometrically; and (iii) establishing closure of those interfaces for a specified grammar. We prove (i)--(iii) for the finite hierarchy in Appendix~\ref{app:grammar} and general composition identities for arbitrary finite depth. The existence of an unlimited hierarchy satisfying the identities' separation hypotheses is not proved.

\paragraph{Model.}
The tiling $\{4,q\}$ is the infinite simply connected regular square tiling with $q$ squares at each vertex. The ant enters a square through a side, reads its bit, flips it, and crosses the next clockwise side for bit $0$, the previous side for bit $1$. All bits are initially zero. Changing the initial entering side is a rotation of the reference frame. Time $t$ is the number of updates already performed, just before the next read. A return means a visit to the initial square, regardless of entering side, at $t>0$. A formal binary word specifies a walk whether or not its read bits agree with the evolving colours. A subword may have nonzero first-read bits even when the full trajectory starts all white.

\section{The return theorem}\label{sec:return}
\begin{theorem}[Eleventh positive return; computer-assisted]\label{thm:return}
For every integer $q\ge7$, the eleventh positive return is at
\begin{align}
R_{11}(q)={}&q^{11}-17q^{10}+114q^9-358q^8+348q^7\notag\\
 &+1078q^6-3985q^5+5279q^4-2765q^3-32q^2+168q.
\end{align}
There are precisely ten earlier positive returns, listed below. The final frame at $R_{11}$ is the identity of the marked-frame group. The number of distinct squares read at $0\le t<R_{11}$ is
\begin{align}
N_{11}(q)={}&q^{11}-20q^{10}+169q^9-781q^8+2119q^7\notag\\
 &-3283q^6+2278q^5+678q^4-2014q^3\notag\\
 &+647q^2+237q-30.
\end{align}
\end{theorem}
For reference, the first ten returns certified in \cite{p10} are
\begin{align*}
R_1&=q,\quad R_2=2q,\quad R_3=q^2,\\
R_4&=q^3-3q,\quad R_5=q(q^2+q-5),\quad R_6=2q(q^2-4),\\
R_7&=q^9-13q^8+58q^7-70q^6-207q^5\\
&\quad+670q^4-500q^3-87q^2+41q,\\
R_8&=R_7+q,\\
R_9&=2q^9-26q^8+116q^7-142q^6-399q^5\\
&\quad+1321q^4-1072q^3-30q^2+77q,\\
R_{10}&=R_9+q.
\end{align*}
The revisit fraction in the fixed prefix is
\[
1-\frac{N_{11}}{R_{11}}=\frac3q-\frac4{q^2}+\frac{13}{q^3}+O(q^{-4}).
\]
This asymptotic is taken in $q$, not in the hierarchy level.

\begin{table}[ht]
\centering
\caption{Two exact finite trace checks. The proof is uniform in the integer valence; these are not its only admissible valences.}
\begin{tabular}{rrrr}
\toprule
$q$ & $R_{10}$ & $R_{11}$ & $N_{11}$\\
\midrule
7 & 5,744,326 & 69,928,733 & 43,374,469\\
8 & 30,059,248 & 532,927,296 & 354,569,482\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Faithful position representation}
Use the rotations $a=rh$, $b=r^{-1}h$, where $r$ is the clockwise quarter-turn at the initial cell centre and $h$ the half-turn at the midpoint of the entering side. These are the frame updates on the right for bits $0$ and $1$. The triangle consisting of that side and the two segments to the cell centre has angles $\pi/q,\pi/q,\pi/2$. The reflection tessellation and its even subgroup yield the faithful presentation
\[
G_0=\langle a,b\mid a^q=b^q=(ab^{-1})^2=1\rangle
\]
(see the Coxeter group background in \cite{davis}). The generators preserve the two vertex classes of the square tessellation. The cell stabilizer in $G_0$ consists of the identity and the half-turn $c=ab^{-1}$. Hence the cell represented by frame $g$ is the coset $g\Hh$, where $\Hh=\{1,c\}$.

Adjoin the involution $s_0$ implementing exchange of $a,b$, put $s_j=a^js_0a^{-j}$, and eliminate $b=s_0as_0$. The extended group is
\begin{equation}
G=G_0\rtimes C_2\cong\W\rtimes C_q,\qquad
\W=\langle s_j\ (j\in\Z/q)\mid s_j^2=1,\ [s_j,s_{j+1}]=1\rangle.\label{eq:group}
\end{equation}
Indeed the original involution and triangle relators are equivalent to the displayed relations and cyclic transport by $a$. Writing $\sigma(s_j)=s_{j+1}$, use pairs $(w,k)$ with product $(w,k)(v,l)=(w\sigma^k(v),k+l)$. In these coordinates $a=(1,1)$, $b=(s_0s_1,1)$, $c=(s_0s_1,0)$. The cell test on a relative frame $(w,k)$ is
\begin{equation}
k=0\pmod q,\qquad w=1\ \text{or}\ w=s_0s_1\quad\text{in }\W.\label{eq:cell}
\end{equation}
We always regard $g\Hh$ as a coset with the subgroup multiplied on the right. In an extended-group computation the centre conjugator may lie outside $G_0$; this coordinate extension does not identify any additional physical cells. The normal form for right-angled Coxeter groups is used throughout: a word can be shortened by deleting two equal letters when all intervening letters commute with that generator; reduced words representing the same element differ by commuting exchanges \cite{davis}.

\subsection{Affine witnesses and the predecessor criterion}
A grammar leaf is a syntactic bit with one index for each enclosing variable repetition. Each index has the form $0\le x<q+B$ for a fixed integer $B$. Constant repetitions are expanded. The time order is the lexicographic order of full syntax paths with repetition indices inserted. Because each repeated body has endpoint conjugate to $a^{\pm1}$ or $b^{\pm1}$, a prefix at a leaf has bounded-length reflection labels and rotation component affine in these indices, modulo $q$. For example, $b^i=(s_0s_i,i)$. Boundedness is for a fixed grammar, not all later levels. A congruence of affine labels is a finite disjunction of equations with constant multiples of $q$: bounded index ranges give a constant bound on the quotient. The same applies to the commuting tests in the full group reduction. Thus position equality is expressible in quantifier-free linear integer arithmetic (QF\_LIA), using the parameter $q$ itself as an integer variable, rather than sampling a finite range of valences.

\begin{lemma}[Predecessor criterion]\label{lem:pred}
For a finite formal binary word with pre-update cells $X(t)$ and bits $w(t)$, let each occurrence have a candidate predecessor $F(t)$ or be a root. Suppose each root has bit zero, each non-root maps to a strictly earlier occurrence at the same cell with opposite bit, the non-root map is injective, and the root cells are pairwise distinct. Then the word is legal on an all-white board and $F$ is the true previous-read map.
\end{lemma}
\begin{proof}
Strict descent and injectivity give disjoint finite chains rooted at the root occurrences. A chain lies in one cell, and two chains cannot lie in that cell because their roots would coincide. The chain is therefore the list of all visits to its cell in increasing time. Its alternating bits beginning with zero agree exactly with the flip rule.
\end{proof}

For a continuous subword $U$, an internal predecessor is intrinsic to that subword: if its predecessor in a larger word is inside $U$, it is also the true preceding read within $U$, and otherwise that occurrence is an internal first visit. Translating the entry frame left-translates every cell, preserving this classification. Consequently the internal predecessor rules of an identical subword can be transferred to a new occurrence using only its syntax address, without requiring the new initial colours to be white.

The preceding ten-return proof uses 3,517 leaf types and 7,724 piecewise-affine rules. For $P_{11}$ the certificate has 15,642 leaf types and 34,170 rules, of which 7,724 are unchanged, 20,028 new internal rules are transported from identical certified subwords, and 6,418 are new boundary rules. Taking all outer repeat indices zero at a reference occurrence isolates the internal maps; these indices may then be freed in the new occurrence. The new rules' partition, order, range, correct bit and cell tests are checked as counterexample queries. Source-target injectivity amongst internal rules follows from the reference map within each occurrence; comparisons involving boundary rules or the earlier prefix are checked explicitly. There are 2,504 distinct coverage obligations and 75,383 additional injectivity checks. The affine witness is supplied, and its validity does not depend on how it was inferred from finite walks.

\subsection{Root separation and absence of extra returns}
Distinct root addresses are compared at their first divergent concatenation or repetition branch. Shared prefix poses cancel exactly. In a repetition, the difference of copy indices modulo $q$ replaces the two outer indices; independent retained indices have box bounds. For example, when $0\le i<q+u$, $0\le j<q+v$ and both repeat lengths are at most $q$, write $\delta=j-i$ and let $d\in\{1,\ldots,q-1\}$ denote a nonzero residue of $\delta$ modulo $q$. If $\delta>0$ then $d\le q+v-1$; if $\delta<0$ then $d=\delta+q\ge1-u$. Thus the disjunction is a necessary condition for a nonzero modular difference. Degenerate fixed indices are handled separately by the generator. An overapproximation of the possible difference domains is safe for exclusion. The root-separation plan has 4,376,433 comparisons, of which 417,972 follow from earlier separations and 124,531 are duplicates under the checked syntax signatures. This leaves 3,833,930 new representatives.

For exact exhaustion of an identity word one can recursively delete any commuting-separated equal pair and impose its label equality and all the necessary commuting congruences. Every actual identity admits such a deletion. Each relative word is tested both by itself and with $c$ appended, imposing zero rotation. A faster equivalent exclusion procedure scans left to right. On a concrete assignment it maintains a reduced prefix, cancelling the newest letter against a matching reachable letter, or appending otherwise. Symbolically it explores all eligible cancellations and an append branch, possibly overapproximating the latter. A branch with prefix length exceeding the remaining letter count cannot contain the actual reduced prefix of an identity. Retaining an overapproximation and insisting every branch fail therefore proves nonidentity. Limits or unresolved branches are not counted as exclusion.

For these fixed queries, phases are signed nested index sums. Each label is a phase plus a fixed offset. A weighted connected-component representation of modular phase equations makes a connected phase difference an integer potential difference; unconnected bounds can be deferred, enlarging the domain. There is a finite cutoff above which all branch tests stabilize. Explicitly, after shifting each phase to the midpoint of its label constants (including the two constants used in the terminal rotation equation), let $\rho_p$ bound the magnitude of its shifted constants, $H=\max_p\rho_p$, $R=\sum_p\rho_p$, let $n+1$ be the number of phases, $O$ bound adjacent phase-origin offsets, and $B$ bound the fixed index-limit constants. A simple path in the component potential forest gives absolute differences bounded by $D=2R+n+1$; equality and commutation tests add at most $2H+1$ and original index differences at most $O$. For $q>D+2H+O+B+6$, nonzero bounded differences are not multiples of $q$, and a residue of a bounded signed integer is either that integer or $q$ plus that integer. Therefore all exact connected-domain inequalities and divisibility tests have the same truth values beyond this bound. The implementation also uses the earlier conservative cutoff with uncentred constants when smaller. Each query includes one representative of the stable tail. This is a finite search with an infinite-valence justification, not an extrapolation.

For another subset of representatives, a heap invariant suffices. A reduced word's dependence partial order has an invariant vector of rank-layer cardinalities. For a cell use the unordered pair of signatures of its two representatives (multiplication by $c$ exchanges them), after suppressing a common global cyclic relabelling. Finite sets of possible signature pairs are certified by exact SMT refutation of the negated allowed set; height and length are coarser invariants. Disjoint certified sets imply different cells. Uncertified sets are never used to prune. The verification covers all new representatives:
\begin{table}[ht]
\centering
\caption{Completed R11 proof obligations. Counts distinguish representative cases and their two group tests.}
\begin{tabular}{lr}
\toprule
Obligation & Count\\
\midrule
New boundary rules checked & 6,418\\
Coverage / injectivity representatives & 2,504 / 75,383\\
Root families & 2,802\\
New root representatives & 3,833,930\\
Certified-signature exclusions & 745,359\\
Exhaustive cancellation exclusions & 3,088,571\\
Cancellation parts & 6,177,142\\
Root chunks audited & 9,358\\
Unresolved new root representatives & 0\\
Origin representatives in $(R_{10},R_{11})$ & 12,089\\
Origin cancellation parts & 24,178\\
\bottomrule
\end{tabular}
\end{table}
The formal length and endpoint of $P_{11}$ follow from the explicit grammar in Appendix~\ref{app:grammar}, using the order-$q$ identities of repeated endpoints. The origin-exclusion checks exhaust the interior after $R_{10}$ using the same cell test \eqref{eq:cell}; the endpoint is the identity. Together with the $P_{10}$ certificate and Lemma~\ref{lem:pred}, this establishes that $P_{11}$ is the true word and that the endpoint is the eleventh return. Distinct read cells are the root count, obtained by summing the products of side lengths of the 2,802 disjoint affine root boxes (355 box shapes). Symbolic expansion gives $N_{11}$ in Theorem~\ref{thm:return}. Numerical evaluation agrees with the two exact finite traces in Table 1. The proof is computer-assisted: the supplementary material contains generators, witnesses, exhaustions and reproducible audit records, not independently kernel-checked formal proof objects.

\section{Exact interfaces for motion words}\label{sec:interface}
Let $T_U$ be the endpoint frame of a word $U$. Record its local first and last occurrences by cell, denoted $F_U,L_U$, and its internal predecessor function. Internal consistency means successive reads at each cell alternate, regardless of the initial bit of that cell.

\begin{theorem}[Concatenation]
The new predecessor links in $UV$ are precisely the pairs of a last read of $U$ and the translated first read of $V$ at a common cell, using entry transformation $T_U$. They form a partial bijection of the boundary lists. Internal links of both children are unchanged. If the number of links is $C$, then $N(UV)=N(U)+N(V)-C$, with $T_{UV}=T_UT_V$. Internal consistency is equivalent to consistency of both children and opposite bits at every new link.
\end{theorem}
\begin{proof}
For any common cell, the last read in $U$ and first in $V$ are consecutive in the joined word. Every other consecutive pair is internal. First and last reads are unique per cell. The count follows by inclusion-exclusion.
\end{proof}

For the rest of the paper assume a rotating word has $T_U=h_U a^{\eps_U}h_U^{-1}$ with $\eps_U=\pm1$. For each visited cell $g\Hh$, write $h_U^{-1}g=(w,k)$ and set
\begin{equation}
\phi=k\pmod q,\qquad K=\sigma^{-k}(w)\Hh\in X:=\W/\Hh.\label{eq:orbit}
\end{equation}
Equivalently the cell is $h_Ua^\phi K$. Left application of $T_U$ keeps $K$ and adds $\eps_U$ to $\phi$. This action on cells is free for its $q$ cyclic elements, since a stabilizer has zero shift. The set of visited phases of a key is $S_U(K)$.

\begin{theorem}[Rotation-orbit repetition]\label{thm:repeat}
For $u\in S_U(K)$ put
\[
d(u)=\min\{d\in\{1,\ldots,q\}:u+\eps_U d\in S_U(K)\}.
\]
In the $i$th copy of $U^r$ ($0\le i<r$), the first read at local phase $u$ has a previous read outside the copy if and only if $i\ge d(u)$. In that case the predecessor is the last local read at phase $u+\eps_Ud(u)$ in copy $i-d(u)$. In particular
\begin{equation}
N(U^r)=\sum_K\sum_{u\in S_U(K)}\min(r,d(u)),\qquad
C=\sum_K\sum_{u\in S_U(K)}\max(r-d(u),0).\label{eq:counts}
\end{equation}
Internal consistency is equivalent to that of $U$ and opposite boundary bits for all $u$ with $d(u)<r$.
\end{theorem}
\begin{proof}
A phase $v$ in copy $j<i$ represents the same cell if and only if $v+\eps_Uj=u+\eps_U i$. The latest possible copy is the one at distance $d(u)$ if it exists. Each local first read is a global first read in exactly $\min(r,d(u))$ copies. Internal links and the new links are all the consecutive reads.
\end{proof}
Reverse the direction of the phase gap to obtain the last-read interface. An identity endpoint is handled by gap one since identical copies revisit the same cells. These results hold for any finite syntax depth. For the fixed affine grammar the relations may also be defined in Presburger arithmetic by projection, complement and minimum of the positive modular distance; no uniform bound on formula size across increasing depth is claimed.

\begin{definition}
$ I_2(U)$ means each $S_U(K)$ fits in a circular arc of length at most two. $J_2(U)$ means all multiple-phase keys have two adjacent phases and shortest reflection length at most two, i.e.
\[
\rad(K)=\min(\len{w},\len{wc})\le2\quad(K=w\Hh).
\]
\end{definition}
For $q\ge7$, $I_2$ is equivalent to every within-key pair having circular distance at most two: translate one phase to zero and compare the most negative and most positive possible offsets in $[-2,2]$. The analogous pair criterion with distance one holds for $J_2$ together with its radius restriction. Under $I_2$, if $r\le q-2$ then all inter-copy predecessor distances are one or two. This is a local boundary property, not a proof of parent closure.

\section{Certified orbit shapes and extension counts}\label{sec:shapes}
\begin{theorem}[All repeated bodies; computer-assisted]\label{thm:shapes}
For all $q\ge7$, the thirteen distinct variable-repeat bodies of $P_{11}$ satisfy $I_2$. The only nonsingleton phase sets are as follows, where $n_1=4q^2-11q+2$ for $W_5$.
\begin{center}
\begin{tabular}{llr}
\toprule
Body & Nonsingleton orbit shape & Number\\
\midrule
$0,1,W_4,W_6,W_7,W_8$ & none & 0\\
$M,Y0,W_3$ & adjacent pair & 1 each\\
$H,W_9$ & adjacent pair & 2 each\\
$W_{10}$ & adjacent pair & 3\\
$W_5$ & adjacent pair & $n_1-6$\\
 & pair at distance two & 1\\
 & three consecutive phases & 3\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}[Certificate and coverage argument]
Extract each distinct repeat structure from the certified $P_{11}$ predecessor map using a reference occurrence with outer indices zero. Internal copy-boundary links are exactly the intrinsic ones by the subword lemma. There are 33 repeat structures, giving 64 candidate rule records (51 normalized tests): 58 gap-one, two gap-two and four empty. For a gap $d$ observed in a repeat of count $r>d$, restrict the copy index to $d$ and count its local domain. SMT proves exact equivalence with 47 normalized boxes; their sizes are products of affine interval lengths. This gives the following short-gap counts per copy:
\begin{center}
\begin{tabular}{lrrr}
\toprule
Body & Longest count in grammar & $\#d=1$ & $\#d=2$\\
\midrule
$0,1$ & $q$ & 0 & 0\\
$M$ & $q-2$ & 1 & 0\\
$H$ & $q-1$ & 2 & 0\\
$Y0$ & $q-3$ & 1 & 0\\
$W_3$ & $q-2$ & 1 & 0\\
$W_4$ & $q-2$ & 0 & 0\\
$W_5$ & $q-5$ & $4q^2-11q+2$ & 1\\
$W_6$ & $q-3$ & 0 & 0\\
$W_7$ & $q-2$ & 0 & 0\\
$W_8$ & $q-5$ & 0 & 0\\
$W_9$ & $q-3$ & 2 & 0\\
$W_{10}$ & $q-4$ & 3 & 0\\
\bottomrule
\end{tabular}
\end{center}
If $r>\lfloor q/2\rfloor$, at most one gap around a key's phase circle can be unobservably long (at least $r$). All gaps less than $r$ are represented by earlier-copy links, using Theorem~\ref{thm:repeat}. It remains to exclude a closed short-gap cycle and long short-gap chains. There are 420 comparisons of one short link's source with another's target (400 for $W_5$, 13 for $W_9,W_{10}$, seven others). Exact affine cell queries exclude 417; the three remaining $W_5$ family pairs $(10,0),(11,1),(12,13)$ each give a unique two-edge chain, verified by all-$q$ witnesses. Their source and target family sets are disjoint, so a third edge is impossible. The single distance-two link does not join any chain. These comparisons establish the shapes for $r>\lfloor q/2\rfloor$. For the small-valence exceptions the entire phase-mask distribution is checked with exact group keys: $W_5,W_8$ at $q=7,8,9,10$, and $W_9,W_{10}$ at $q=7,8$. The finite computations distinguish full keys, not only hashes, and reject a capacity or key-length overflow. They give the same shapes. Thus the classification covers every integer $q\ge7$.
\end{proof}
The count identities yield, for fully separated bodies, $N(U^r)=rN(U)$ if $r\le q$; for a body with $k$ adjacent phase pairs, $N(U^r)=rN(U)-(r-1)k$ if $1\le r\le q-1$. For $W_5$ and $1\le r\le q-2$,
\[
N(W_5^r)=rN(W_5)-(r-1)(4q^2-11q+2)-\max(r-2,0).
\]
The certified short-gap bits also give internal consistency over these count ranges (the missing $W_5$ gap-two check at $q=7$ was made by a direct exact trace). A longer actual concatenation additionally needs its initial colour and other boundary conditions. At $r=q$ the long gaps can introduce new colour constraints, so the count alone does not certify legality.

\section{Transport between rotation centres}\label{sec:transport}
Write $P=U_1^{r_1}\cdots U_m^{r_m}$ with rotating children and parent, and let
\[
E_j=\prod_{k<j}T_{U_k}^{r_k},\qquad
D_j=h_P^{-1}E_jh_{U_j}=(v_j,b_j).
\]
The order in the product is increasing $k$. A placement means one such immediate child block, including all its $r_j$ copies. A zero repeat has no cells. Placement numbering follows the grammar traversal in Appendix~\ref{app:grammar}.
\begin{theorem}[Centre transport]\label{thm:transport}
For a child read at $(K,\phi)$ in copy $i$, the parent key and phase are exactly
\begin{equation}
\alpha=b_j+\phi+\eps_j i,\qquad K'=M_j(\alpha)K,\qquad
M_j(\alpha)=\sigma^{-\alpha}(v_j).\label{eq:transport}
\end{equation}
Furthermore $D_1=h_P^{-1}h_{U_1}$ and
$D_{j+1}=D_j a^{\eps_j r_j}h_{U_j}^{-1}h_{U_{j+1}}$.
\end{theorem}
\begin{proof}
The local transformed frame represents $D_j a^{\phi+\eps_j i}K=a^\alpha\sigma^{-\alpha}(v_j)K$, which is exactly the orbit normal form. The second claim follows by updating $E_j$ with $T_{U_j}^{r_j}$.
\end{proof}
Changing $h_U$ to $h_U a^z$ shifts that coordinate's phase by $-z$ and leaves its key fixed. In nested placements the relative centre transformations multiply. Thus the formula extends to arbitrary finite depth. Parent endpoint rotation is an independent assumption, checked in the explicit grammar.

\begin{table}[ht]
\centering
\caption{Chosen centre gauges and rotation signs. Lists denote reflection words in $\W$ followed by the shift component.}
\begin{tabular}{crlr}
\toprule
Body & $\eps$ & $h_U=(w,k)$ & Placement count for higher bodies\\
\midrule
$W_3$ & $+1$ & $([1],0)$ & --\\
$W_4$ & $-1$ & $([1,0],0)$ & --\\
$W_5$ & $-1$ & $([0,2],1)$ & --\\
$W_6$ & $+1$ & $([0,3,2],2)$ & 11\\
$W_7$ & $-1$ & $([0,3,2,1],0)$ & 12\\
$W_8$ & $-1$ & $([0,3,1,3],2)$ & 13\\
$W_9$ & $+1$ & $([0,3,1,4,3],3)$ & 113\\
$W_{10}$ & $-1$ & $([0,3,1,3,5,4],4)$ & 116\\
\bottomrule
\end{tabular}
\end{table}
For the same source key transported by walls $M,N$, a collision means $N^{-1}M\in w\Hh w^{-1}$ for $K=w\Hh$. Hence abelianization in $(\Z/2)^q$ gives the necessary symmetric-difference test on the odd supports of $M,N$. In a single placement, if $v_j$ is a single reflection, this forces a nonzero phase difference to be adjacent; if $v_j$ is a product of two adjacent reflections it excludes all nonzero differences (for $q\ge7$). These tests do not exclude collisions between different source keys.

\begin{lemma}[Nontrivial stabilizer and localization]\label{lem:centralizer}
Let $A=\langle s_0,s_1\rangle$, and let $c=s_0s_1$. For a group element $u=xz$ in its length-additive right-parabolic decomposition with $z\in A$,
\[
\len{ucu^{-1}}=2\len{x}+2,\qquad
\rad(u\Hh)=\len{x}+\delta,\quad \delta\in\{0,1\}.
\]
In particular $C_{\W}(c)=A$. If $M\ne N$ and $MK=NK$, there are precisely two possible keys $K$ if there is a solution, and zero otherwise. The common image has radius at most $\len{MN^{-1}}/2\le(\len M+\len N)/2$.
\end{lemma}
\begin{proof}
The minimal representative $x$ has neither $s_0$ nor $s_1$ as a right descent. Both commute with $z$, so $ucu^{-1}=xcx^{-1}$, which is reduced: any cancellable pair spanning the middle must commute with both generators of $c$, hence have label 0 or 1 and contradict the descent property. A pair at either boundary also contradicts that property. The length formula and the two cosets of $\Hh$ in $A$ give the claimed radius relation and centralizer. For the collision, $N^{-1}M=ucu^{-1}$. All solutions are $u_0 A$ if any exists; these yield precisely two cosets. Conjugating by $M$ and applying the length formula to the image gives the bound.
\end{proof}
For the $265$ higher-parent placements, the independent same-source check uses the lemma and support contact: if two nonempty walls have disjoint nonadjacent supports, the associated parabolics form a free product, so the relative product is neither identity nor a conjugate involution. The possible nonzero phase differences are consequently restricted to shifts that align or adjoin support labels. For fixed integer-labelled walls of label-span $m$, all contact shifts stabilize in their integer representatives for $q\ge\max(7,4m+8,2\max|\text{label}|+8)$; the remaining valences are checked exactly. Identity-wall cases are treated separately. The check covers 2,979,664 representatives, with 292 nonadjacent phase candidates expanded to placement/key pairs and excluded by 270 distinct affine membership queries. The only aligned-wall family at distinct phases is also excluded by direct membership. Thus same-source collisions in these five parents are adjacent and local. Different-source localization below uses the complete predecessor-derived shape certificate, not this check alone.

\section{Central localization and provenance}\label{sec:central}
\begin{theorem}[Complete central profiles; computer-assisted]\label{thm:profile}
For every $q\ge7$, the bodies $W_6,\ldots,W_{10}$ satisfy $J_2$. Their complete key-phase sets at $\rad(K)\le2$ are listed in Table~\ref{tab:profile}; all other keys have a single phase. The multiple-phase keys are exactly those in Table~\ref{tab:prov}.
\end{theorem}
\begin{table}[ht]
\centering\small
\caption{Exact radius-two profiles. All indices and phase expressions are modulo $q$; $a,b$ in this table are integer labels. Union entries do not count duplicate coset representations twice.}\label{tab:profile}
\begin{tabular}{c p{0.68\linewidth} r}
\toprule
Body & Key and phase entries $(K,\phi)$ & Keys\\
\midrule
$W_6$ & $(s_b\Hh,1-b)$, $2\le b\le q-1$ & $q-2$\\
$W_7$ & $(s_as_b\Hh,1-a)$, $2\le b\le q-1$, $b\ne a,a+1$, $(a,b)\ne(0,q-1)$ & $(q-1)(q-3)$\\
$W_8$ & $(s_as_b\Hh,-a)$, $2\le b\le q-1$, $b\ne a,a\pm1$, $(a,b)\notin\{(0,2),(1,q-1)\}$ & $(q-1)(q-4)$\\
$W_9$ & $W_6$ profile plus $(s_0\Hh,0),(s_0\Hh,1),(s_{-1}\Hh,1)$ & $q-1$\\
$W_{10}$ & $(s_as_b\Hh,-a)$ with $b\ne1,a,a-1$; also $(\Hh,0),(\Hh,-1),(s_1s_{-1}\Hh,0)$ & $(q-1)(q-2)$\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}
By Theorem~\ref{thm:shapes}, $W_6,W_7,W_8$ have no multiple-phase keys, and $W_9,W_{10}$ have exactly two and three adjacent pairs. To certify the central occupancy, use \eqref{eq:transport}. We give the witness construction in Appendix~\ref{app:central}; the arithmetic certificates independently check all fixed seed addresses. Necessity for the first three rows is established by 315, 630 and 1,260 QF\_LIA counterexample conditions respectively (105, 210, 420 leaf types, three counterexample types each). These tests exhaust radius zero, one and two, using both coset representatives and the commuting alternatives at length two, and reject every undescribed key or phase.

For $W_9,W_{10}$ use the parity of the centre. Every binary-walk frame has even total reflection parity, since $a,b$ do. Normalization by $h_U^{-1}$ fixes the parity of every key to the parity of $h_U$; right multiplication by $c$ does not change it. There are $1$ radius-zero, $q-1$ radius-one, and $q^2-3q+1$ radius-two keys: of the $q(q-2)$ reduced length-two group elements, remove $c$, and identify $q-2$ pairs ending in 0 or 1. The total radius-two ball has $(q-1)^2$ keys. The $W_9$ centre is odd, so only the $q-1$ length-one keys are possible within the ball; the witnesses occupy every one. The $W_{10}$ centre is even, hence there are $(q-1)(q-2)$ possible keys; its displayed family generates them all (one duplication between $(a,b)=(2,0)$ and $(1,2)$, plus the identity key). The witnesses exhibit the two and three adjacent phase pairs, all within the ball. The complete orbit-shape result forbids any additional phase pair, including outside the ball, so these profiles are exact. This last step depends on the earlier predecessor certificate, unlike the direct central exclusions for $W_6$--$W_8$.
\end{proof}

\begin{theorem}[Placement provenance; computer-assisted]\label{thm:prov}
For the five multiple-phase keys of Theorem~\ref{thm:profile}, the complete sets of immediate placements containing each phase are precisely those in Table~\ref{tab:prov}, uniformly for all integer $q\ge7$. There are fifteen incidences and eleven ordered placement pairs across the listed phase pairs (ten pairs with distinct placements).
\end{theorem}
\begin{table}[ht]
\centering
\caption{Complete provenance of the multiple-phase keys. The phase order in each pair specifies the order of the placement-pair Cartesian product.}\label{tab:prov}
\begin{tabular}{cccll}
\toprule
Parent & Key & Phase pair & Placements, first phase & Placements, second phase\\
\midrule
$W_9$ & $s_0\Hh$ & $0,1$ & 27,28 & 29\\
$W_9$ & $s_{-1}\Hh$ & $1,2$ & 27 & 23,30\\
$W_{10}$ & $\Hh$ & $0,-1$ & 29,30 & 30\\
$W_{10}$ & $s_1s_2\Hh$ & $-2,-1$ & 30,115 & 27,28\\
$W_{10}$ & $s_1s_{-1}\Hh$ & $0,-1$ & 27 & 115\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}
For a prescribed parent phase $\alpha$ and target key $K'$, invert \eqref{eq:transport}. The requested child key is $M_j(\alpha)^{-1}K'$ and its phase must be in
\[
A_j(\alpha)=\{\alpha-b_j-\eps_j i\bmod q:0\le i<r_j\}.
\]
Existence of the fifteen displayed incidences is checked using explicit addresses (Appendix~\ref{app:central}). The full candidate list has $4\cdot113+6\cdot116=1148$ placement/phase queries. Excluding the fifteen positive cases leaves 1,133 physical exclusions. Deduplicating by the child body, repeat count, shift, rotation sign, inverse target key, and target phase gives 1,015 conditions. Every condition is excluded, as detailed below. Thus the displayed placement sets are exact. Products of the two sets for each key give $2+2+2+4+1=11$ pairs; the identity key in $W_{10}$ admits $(30,30)$ in addition to $(29,30)$.
\end{proof}

\subsection{Uniform symbolic membership exclusions}
To decide an inverse membership query, expand the child grammar into its affine leaf families. Each family contributes an affine phase $\phi(x)$ and key word $V(x)$ on an affine box; the target equality is $V(x)^{-1}K_c\in\Hh$. With outer count $q-d$ and sign $\eps=\pm1$, a copy index exists exactly when
\[
\phi(x)+b_j-\alpha\not\equiv\eps k\pmod q\quad (k=1,\ldots,d).
\]
Indeed the unique residue of $i$ from the phase equation must avoid the $d$ missing residues $-1,\ldots,-d$. For count one, require phase equality. This removes the outer copy index exactly, including the case of a full cycle. Remaining index bounds and modular comparisons are finite Boolean combinations of linear integer constraints. We use the Z3 solver \cite{z3} with exact integer variables $q\ge7$.

Of the 1,015 distinct exclusions, 994 are direct affine-leaf refutations, while 21 use the already exact central profiles (18 $W_7,W_8$ and three $W_9$ cases). The final batch of 19 direct conditions contains 4,761 leaf queries, or 4,545 after duplicate removal. Four proof modes suffice:
\begin{enumerate}
\item Structural simplification: inconsistent phase or parity constraints.
\item Abelianization: the relative wall word must have parity zero or $\{0,1\}$; the constraints for parity plus phase are unsatisfiable.
\item Full symbolic normal form: implement the append-and-cancel reduction as Boolean tests of affine equality and adjacency; the resulting word must be empty or the commuting pair 0,1.
\item Lazy normal-form region exclusion: use a model of the remaining parity and phase formula, perform exact reduction and record the actual label-equality and adjacency decisions as a conjunction $C$. If the word is outside $\Hh$, record enough final-label conditions to certify that exclusion throughout the region $C$. Add $\neg C$ to the formula. An eventual unsatisfiable formula proves exclusion; an iteration/time limit does not.
\end{enumerate}
The fourth mode is sound because a recorded decision trace forces the same cancellation choices for every assignment in its region. To certify nonmembership for a surviving length-two word, either its labels are not the set $\{0,1\}$, or the recorded decisions force a different reduced length. All 7,607 rejected model regions used in the lazy proofs were checked with a separate cancellation reducer; the 913 resulting UNSAT queries were reconstructed and replayed. The coverage of all leaf queries was regenerated. Ten hard leaves were additionally checked with a different pairing encoding: matched equal letters may cross only when the two generators commute. Necessity follows by considering the first-deleted crossing pair; sufficiency follows by removing a shortest-span pair, whose inner letters must be matched outside and commute with it. Append $c$ for the second membership alternative. This is a cross-check of selected hard leaves, not a second full implementation of every condition.

\begin{table}[ht]
\centering
\caption{Complete incidence exclusion record. The residual leaf count is distinct from the count of placement/phase conditions.}
\begin{tabular}{lr}
\toprule
Item & Count\\
\midrule
Positive placement/phase incidences & 15\\
Physical excluded queries & 1,133\\
Distinct exclusions & 1,015\\
Direct affine-leaf conditions & 994\\
Exact-profile exclusions & 21\\
Residual batch: physical leaves / distinct leaves & 4,761 / 4,545\\
Structural / parity & 124 / 1,705\\
Full symbolic reduction / lazy reduction & 1,803 / 913\\
Unresolved distinct exclusions & 0\\
\bottomrule
\end{tabular}
\end{table}
This audit establishes the provenance at each specified key independently of merely reading the parent predecessor table. Completeness of the global list of five multiple-phase keys still follows from Theorem~\ref{thm:shapes}; the 21 profile-based exclusions have the indicated dependencies. There is no claim that every exclusion has a separate proof independent of all previous results.

\section{Two-body separation at arbitrary finite depth}\label{sec:separation}
\subsection{Short prefixes and common tails}
For two group representatives $u,v$ of source keys, a coincidence after transport by $M,N$ is $Mu=Nv$, for a suitable choice of the two representatives of each coset. Both representatives are necessary for exactness.
\begin{lemma}[Common tail]
There are length-additive decompositions $u=pt,v=rt$ with
$\len p+\len r=\len{vu^{-1}}$. Thus when $Mu=Nv$ we have
$Mp=Nr$ and $\len p+\len r\le\len M+\len N$.
For any single reduced group representative, at most $(R+1)(R+2)/2$ different prefix removals of length at most $R$ are needed to record the possible tails.
\end{lemma}
\begin{proof}
Peel common right descents from $u,v$ until none remain, forming the shared suffix $t$. Then $rp^{-1}$ is reduced: a possible cancellation across its two parts would give a common right descent. This proves the length identity. The heap of a reduced word has width at most two, since its incomparable labels must be mutually commuting and distinct and the commutation graph is a cycle (with $q\ge7$). By the chain decomposition theorem for finite partially ordered sets \cite{dilworth}, the heap splits into at most two chains. A removable left prefix corresponds to an order ideal; each chain contributes an initial segment. Pairs of segment lengths summing to at most $R$ number $(R+1)(R+2)/2$.
\end{proof}
For a support set $S$ containing the labels of both transformations use the standard left-parabolic factorization $u=p_S t_S$ with $p_S\in\mathcal W_S$, $t_S$ the unique minimal left-coset representative. The minimal tail remains invariant under left multiplication by $\mathcal W_S$. Therefore comparisons reduce to a common tail and equality of transported prefixes. In particular if $\len{t_S}\ge5$, any image with this tail has shortest coset length at least $\len{t_S}-2\ge3$, so a coincidence at distinct phases violates $J_2$. For a future transformation $M$, take $T=S\cup\supp M$ and factor $u=p_Tt_T$ followed by $Mp_T=p_S z$ relative to $S$. Then $Mu=p_S(zt_T)$ is the $S$ factorization; minimality follows from the absence of $T$-left descents in $t_T$ and of $S$-left descents in $z$. This is an exact interface, but support size can grow.

\subsection{Separation as an exact recursive relation}
Define $L_U(A)=\{K:S_U(K)\cap A\ne\varnothing\}$ for any set $A\subseteq\Z/q$. For a wall word $g$ and a finite exception set $E\subseteq X$ define
\[
\D(U,V;A,B;g,E):\quad L_U(A)\cap g^{-1}L_V(B)\subseteq E .
\]
A placement contributes $M_j(\alpha)L_{U_j}(A_j(\alpha))$ to $L_P(\{\alpha\})$.
\begin{theorem}[Exact two-body pullback]\label{thm:pullback}
Let parents $P,Q$ have immediate placements $(U_j,M_j,A_j)$ and $(V_k,N_k,B_k)$ as above. Then $\D(P,Q;A,B;g,E)$ is equivalent to all the conditions
\begin{equation}
\D\big(U_j,V_k;A_j(\alpha),B_k(\beta);
N_k(\beta)^{-1}gM_j(\alpha),M_j(\alpha)^{-1}E\big)\label{eq:pullback}
\end{equation}
over $\alpha\in A,\beta\in B$ and all placements $j,k$. The exception cardinality is invariant under each pullback.
\end{theorem}
\begin{proof}
A parent intersection candidate is a transported pair $M_jK,N_kL$ with $gM_jK=N_kL$. This equality is equivalent to $L=N_k^{-1}gM_jK$, and the parent's exception condition is exactly $K\in M_j^{-1}E$. Take unions over all phases and placements. Left translation on the coset space is a bijection.
\end{proof}
Taking $P=Q$, $g=1$ and distinct singleton phases recovers the $J_2$ preservation conditions: for nonadjacent phases use $E=\varnothing$; for adjacent phases use the radius-two ball. The finer exception sets from Table~\ref{tab:prov} give exact known conditions of cardinality at most two. Theorem~\ref{thm:profile} thus implies all these child queries for the specified five parents. This is a logical consequence of the earlier complete classification, not a new independent all-valence far-collision exclusion.

If a class of query types is closed under \eqref{eq:pullback}, or all its descendant queries are discharged as base cases, induction on the sum of the two syntax heights proves their validity. A finite parametric description of such a closed class for all future $W_n$ would provide a route to unbounded-depth preservation. The relative-wall length and radius of the translated exceptions need not stay bounded merely because their cardinality does.

\subsection{Fixed-support projections and exact removal of exceptions}
For a generator subset $T$, sending $s_j$ to itself for $j\in T$ and to 1 otherwise defines a group retraction $\rho_T:\W\to\mathcal W_T$. It induces the map $\pi_T:X\to\mathcal W_T/\rho_T(\Hh)$ with $\pi_T(gK)=\rho_T(g)\pi_T(K)$. Let $m_U(K,\alpha)$ be the number of reads with that key and phase, and $f_U^T(x,\alpha)$ the sum of these counts over $K$ projecting to $x$. Then
\begin{align*}
f_P^T(x,\alpha)&=\sum_{j,i} f_{U_j}^T(\rho_T(M_j(\alpha))^{-1}x,\alpha-b_j-\eps_j i),\\
m_P(K,\alpha)&=\sum_{j,i} m_{U_j}(M_j(\alpha)^{-1}K,\alpha-b_j-\eps_j i).
\end{align*}
Both sums range over all placements $j$ and $0\le i<r_j$.
No support expansion is needed in the projected histogram. The exact unprojected multiplicity recursion permits removal of just the reads at exceptions, not the whole projected bin:
\[
f_{U\setminus E}^T(x,A)=\sum_{\alpha\in A} f_U^T(x,\alpha)
-\sum_{\substack{K\in E:\pi_T(K)=x\\\alpha\in A}}m_U(K,\alpha).
\]
\begin{proposition}[Sufficient projection separation]
If $\rho_T(g)\supp f_{U\setminus E}^T(\cdot,A)$ and
$\supp f_V^T(\cdot,B)$ are disjoint (summing phases on the latter side), then $\D(U,V;A,B;g,E)$ holds.
\end{proposition}
\begin{proof}
A forbidden source key outside $E$ would have a positive remaining count, and its transported key would have positive count in the other histogram at the same projected image, a contradiction.
\end{proof}
The converse need not hold. A finite benchmark at $q=7$ examines the actual nonempty placement/phase slice pairs of the five higher bodies. Supports of at most three generators exclude 129,939 of 173,068 pairs, or 75.08\%; 43,129 pairs survive the filter and are not thereby counterexamples. A separate exact walk check for $q=7,8$ totals 122,491,386 reads of the five bodies and confirms all central phase masks and provenance. This finite comparison is distinct from the all-$q$ symbolic exclusion.

\section{Why localization is not an unconditional invariant}
Even a one-reflection change of centre can expose a large hidden phase overlap. The word $W_6$ contains $W_5$ in its first placement, with relative centre $(s_1,-1)$. By changing the parent centre to that child's centre, its orbit profile includes that of $W_5$, which has three consecutive phases and $4q^2-11q$ multiple-phase keys, exceeding the radius-two ball. More strongly, define the formal rotating word
\[
P=W_6\,\word{110}\,1^{q-2}0\,1^{q-2}0\,1^{q-3}.
\]
From the grammar endpoint identities,
\[
T_{W_5}=bcb^{-2},\quad T_{W_6}=b^2cbcb^{-2},
\]
\[
T_{W_6}^{-1}T_{W_5}=b^2ab^{-2}ab^{-2}ab^{-3},
\]
and hence $T_P=T_{W_5}$.
Decompose the new word into $W_6$ and single-bit children. Each satisfies $J_2$, but $P$ contains a copy of $W_5$ in its own rotation coordinates (up to phase gauge). It fails $J_2$ for every $q\ge7$. This is a counterexample among formal binary words, not a claim that this concatenation is a legal all-white trajectory.
Thus any induction through future actual ant words must impose additional grammar-specific separation and centre restrictions.

\section{Conclusion and reproducibility statement}
The eleventh-return theorem extends precise finite-prefix knowledge on hyperbolic square tilings to all $q\ge7$. The rotation interface, centre transport, central profiles and exact placement provenance explain the limited form of inter-copy contact in the known hierarchy. The two-body pullback permits new parent separation obligations to be expressed entirely in terms of their children and explicitly transported exceptions. These structural results allow one to seek new recursion laws instead of repeating a full expanded-walk computation. They do not establish the generator of $W_{11}$, the twelfth return, a closed class of separation queries for all heights, or infinite recurrence. The endpoint formula and colour legality of new grammars must also be proved. A proof of absence of a highway is not implied.

\paragraph{Data and code availability.}
The complete reproducibility materials are available at \url{https://github.com/daesaka/langton-eleventh-return-verification}. The repository includes the incremental eleven-return certificate, orbit and transport checks, central-profile proof, and completed provenance proof, with a reproduction guide and SHA-256 manifests. The earlier ten-return computational dependency is reconstructed from the two published archives at \url{https://github.com/daesaka/langton-tenth-return-verification} using a small bridge supplied in the new repository. All 3,605 original computational files match byte for byte after reconstruction; only one historical verifier file needs to be supplied separately. The previous manuscript files are not required for verification. The five new checkpoint archives are retained byte for byte, with the historical hash of the original ten-return archive recorded alongside the per-file verification manifest for the reconstructed baseline. All valence-uniform numerical exclusions use exact integer arithmetic and Coxeter relations; the fixed small exceptional valences are fully enumerated. The submission audit regenerated symbolic lengths, audited predecessor coverage and 9,358 root receipts, recomputed root counts, rechecked the 13-body orbit summary and regenerated residual provenance coverage. All 913 lazy query certificates were re-executed with UNSAT results. The audit is supplied with the reproducibility materials. This is not a second independent execution of all millions of root tests or a formal proof-assistant verification. The result rests on the analytic arguments, explicit witness coverage, correct implementation and exact solver outcomes. External independent review remains desirable.

\paragraph{AI assistance.}
Generative AI (ChatGPT) was used extensively for research assistance, devising and implementing verification methods, and preparing this manuscript. The claims are specified by mathematical statements, explicit witness data and reproducible checks. The human contributor directed the investigation and revisions; this text is primarily AI-generated. No independent human verification, external peer review, or proof-assistant formalization is claimed.

\appendix
\section{Explicit grammar and numbering}\label{app:grammar}
All juxtaposition below is binary concatenation, $0,1$ are individual letters, and superscripts denote repeat counts. The definitions (in the indicated order) are independent of any inferred formula for a future level. They are the expressions in \texttt{J2/bridge\_grammar.py} of the P11 archive (names $Y0$, \texttt{Tail}, \texttt{N2}, \texttt{Rest}, \texttt{head9}, \texttt{tail9}, \texttt{head10} correspond to $Y0,T,N,V,E,Q,E_{10}$).
\begin{align*}
Y&=1^q,\quad X=0^q,\quad M=1X,\quad H=0M^{q-2}Y,\quad L=0M^{q-4},\\
I&=0^{q-1}H^{q-1}L\word{11},\\
W_3&=\word{00}M^{q-3}YH^{q-2}L\word{110},\quad W_4=W_3^{q-2}0,\\
J_0&=L\word{11011}0M^{q-3}Y,\\
K&=Y\,0\,1^{q-4}H^{q-2}J_0H^{q-2}L\word{110},\\
A&=Y\,0\,1^{q-4}H^{q-2}0M^{q-5}\word{11},\\
U&=W_4^{q-2}AW_3^{q-4}0,\quad W_5=W_4^{q-2}KW_3^{q-5}0,\\
W_6&=W_5^{q-5}U,\quad G=W_5^{q-6}U,\\
W_7&=W_6^{q-3}G,\quad W_8=W_7^{q-2}W_6^{q-5}G,\\
D&=Y\,0\,1^{q-5}H^{q-2}L\word{110},\quad J=0M^{q-3}YH^{q-2}L\word{110},\\
F&=W_7^{q-3}W_6^{q-3}W_5^{q-5}W_4^{q-2}A,\\
B&=FW_3^{q-5}0W_4^{q-2}D\word{10},\\
Z&=JW_3^{q-5}0W_4^{q-2}D\word{111}JW_3^{q-6}0,\\
T&=ZW_6^{q-5}G,\quad N=FW_3^{q-6}0W_6^{q-4}G,\\
V&=\word{100}(Y0)^{q-3}\word{010011}T,\\
E&=W_8^{q-5}BY0^{q-4},\quad Q=0^3VN,\\
W_9&=EY0Q,\quad\widetilde W_9=E0YQ,\quad W_9^-=E0Q,\\
E_{10}&=W_8^{q-6}BY0^{q-5}Y\word{00},\\
W_{10}&=E_{10}Y\word{000}VNW_9^{q-3},\\
L_0&=E_{10}1^{q-2}\word{00}1^{q-2}\word{000}(Y0)^{q-4}\word{0110011}ZW_6^{q-4}G .
\end{align*}
Here $Y0$ is the two-block word $1^q0$, not a subscript.
With $S=IW_4W_5W_6W_7W_8$,
\begin{align*}
P_7&=SE0,\quad P_8=P_7Y,\quad P_9=S\widetilde W_9E,\quad P_{10}=P_9Y,\\
P_{11}&=S\widetilde W_9W_9^{q-3}W_{10}^{q-4}L_0W_9^-W_9^{q-4}E_{10}1^{q-2}0.
\end{align*}
The names are scoped to this appendix. The syntax code fixes the nesting of concatenations, preserving the original leaf numbering for the witness. For immediate placements, traverse the parent's syntax tree from left to right, stopping when a proper child is a named repeated body ($0,1,M,H,Y0,W_3,\ldots,W_{10}$), or is a repetition node; otherwise descend through concatenations. A named child not repeated has count one. Number the resulting list from zero. The exact centres and placement words are generated by \texttt{J9/inspect\_centers.py} and \texttt{J9/center\_transport.py}. This convention, including zero repetition placements, makes Table~\ref{tab:prov} reproducible.

\section{Central witness families and incidence addresses}\label{app:central}
The fixed seed witnesses are the local key $\Hh$ with phases $0,-1,-2$ in $W_5$ (placements 9,8,7, respectively), and $s_0\Hh$ with phase 0 in $W_3$ (placement 0). Verification uses the equality test \eqref{eq:cell} and the affine address domain. The transport formula yields the following families, with indices modulo $q$.
\begin{itemize}
\item $W_6$: placement 0 has $D=(s_1,-1)$ and transports the three $W_5$ seed phases to keys $s_b\Hh$ with $b=2-\phi+i$, $0\le i\le q-6$. This covers $2\le b\le q-2$ with phase $1-b$; placement 9 transports the $W_3$ seed to $b=q-1$, phase 2.
\item $W_7$: placement 0 transports $W_6$'s profile with $D=(s_1,2)$, yielding $a=b-2-i$ and $\alpha=1-a$, $0\le i\le q-4$. This covers nonadjacent $a,b$. The $W_5$ seeds at placement 1 produce $a=b+1$, $b=2,\ldots,q-3$, and placement 10 supplies $b=q-2$.
\item $W_8$: placement 1 transports $W_6$ to the pairs with circular distance at least three; placement 2 transports $W_5$ seeds to $a=4,\ldots,q-1$, $b=a-2$, and placement 11 supplies $(0,q-2)$. The last copy of $W_7$ in placement 0 produces the other distance-two pairs $b=a+2$, $1\le a\le q-3$. The phase is $-a$ in each family.
\item $W_9$: placement 26 gives $s_b\Hh$ for $2\le b\le q-3$, phase $1-b$. Placements 24,30,28,29 give $s_{q-2}$ at 3, $s_{q-1}$ at 2, $s_0$ at 0, and $s_0$ at 1, respectively (cosets understood); placement 27 supplies $s_{q-1}$ at 1.
\item $W_{10}$: placement 115 transports the $W_9$ family to all nonadjacent cases; using the two phases of $s_0\Hh$ supplies the alternative representatives with $b=0$. Placement 26 supplies $b=a+1$, $a=2,\ldots,q-4$, and placements 24,32,28 supply the remaining $a=q-3,q-2,1$. Placement 27 supplies $s_1s_{-1}\Hh$ at 0. Placements 29 and 30 supply $\Hh$ at 0 and $-1$.
\end{itemize}
The range and witness verification scripts in the localization archive reproduce these families. To make the placement provenance existence claims completely explicit, Table~\ref{tab:witness} specifies the child key, phase, and copy index for every positive incidence. A label list denotes the corresponding product of reflections, with the subgroup implicit. The $W_9$ child keys used at placement 115 are established by the direct witness families above. All copy indices are within range for $q\ge7$. Each equality can be checked by \eqref{eq:transport}; label congruences involving fixed signed labels stabilize past their maximum difference plus one, and the finite residual valences are checked.
\begin{table}[ht]
\centering\small
\caption{All fifteen affine existence witnesses for the provenance theorem. A dash denotes the empty reflection word.}\label{tab:witness}
\begin{tabular}{ccrrrrcr}
\toprule
Parent & Parent key & Phase & Place & Child & Child key & Child phase & Copy\\
\midrule
$W_9$ & $s_0$ & 0 & 27 & 1 & $s_0$ & 0 & 0\\
$W_9$ & $s_0$ & 0 & 28 & 0 & -- & 0 & 0\\
$W_9$ & $s_0$ & 1 & 29 & 0 & -- & 0 & 0\\
$W_9$ & $s_{-1}$ & 1 & 27 & 1 & $s_0$ & 0 & 1\\
$W_9$ & $s_{-1}$ & 2 & 23 & 1 & $s_0$ & 0 & 0\\
$W_9$ & $s_{-1}$ & 2 & 30 & 0 & -- & 0 & 0\\
$W_{10}$ & -- & 0 & 29 & 0 & -- & 0 & 0\\
$W_{10}$ & -- & 0 & 30 & 1 & $s_0$ & 0 & $q-1$\\
$W_{10}$ & -- & -1 & 30 & 1 & $s_0$ & 0 & $q-2$\\
$W_{10}$ & $s_1s_2$ & -2 & 30 & 1 & $s_0$ & 0 & $q-3$\\
$W_{10}$ & $s_1s_2$ & -2 & 115 & $W_9$ & $s_0$ & 1 & $q-4$\\
$W_{10}$ & $s_1s_2$ & -1 & 27 & 1 & $s_0$ & 0 & 0\\
$W_{10}$ & $s_1s_2$ & -1 & 28 & 0 & -- & 0 & 0\\
$W_{10}$ & $s_1s_{-1}$ & 0 & 27 & 1 & $s_0$ & 0 & 1\\
$W_{10}$ & $s_1s_{-1}$ & -1 & 115 & $W_9$ & $s_{-1}$ & 2 & $q-4$\\
\bottomrule
\end{tabular}
\end{table}

\end{document}